\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem{mainthm}{Theorem}
\kiwititle{Families with constant cross unions}{The constant-union conjecture of Ahlswede, Cai and Zhang}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
We determine the maximum product of the sizes of two families of subsets of an $n$-set for which every cross union has size $\delta$. The answer is the largest of $2^m\binom{n-m}{\delta-m}$ over $0\le m\le\delta$, as conjectured by Ahlswede, Cai and Zhang. We classify all maximizing pairs. The argument bounds the entropy lost on exposing affine coordinates and then reverses the coordinate deletions to recover the extremizers.
\end{abstract}
\maketitle

\section*{Introduction}

Ahlswede, Cai and Zhang~\cite[Section 4, p.~81]{ACZ} conjectured that
the largest product of two family sizes, when every cross union has size
$\delta$, is $\max_{0\le m\le\delta}2^m\binom{n-m}{\delta-m}$.
Complementing both families turns the question into one about
intersections of size $t=n-\delta$.

\begin{mainthm} Let $0\le t\le n$ and let $\mathcal A,\mathcal B$ be two families of subsets of $[n]$ such that $|A\cap B|=t$ for every cross pair. Put $c_j=\binom{2j}{j}/4^j$ for $j\ge0$. The maximum product $|\mathcal A||\mathcal B|$ is
\[
 \max_{0\le m\le n-t}2^m\binom{n-m}{t}
 =\begin{cases}
 2^n c_t & n\ge 2t-1,\\
 \binom nt & t\le n<2t-1.
 \end{cases}
\]
\end{mainthm}

Indeed, the two expressions agree by taking successive ratios of $2^{-j}\binom jt$ on $t\le j\le n$. For each $m$ take a fixed set of size $n-m$ against all sets selecting exactly $t$ of those coordinates, with arbitrary choices on the rest.

For $t=0,1$ see \cite[Remark 1]{ACZ} and Frankl and Rödl~\cite[Proposition 10.1 and Theorem 10.2(ii)]{ref1}.
Keevash and Sudakov~\cite{ref2} handled $t=2$.
For all sufficiently large $t$, Alon and Lubetzky~\cite[Theorem 1.1]{ref3}
proved the bound $2^n c_t$ for every $n$ and classified the pairs attaining it.
They asked for an extension to all $t$ \cite[Section 7]{ref3}.
We give this extension and determine the smaller maximum for $t\le n<2t-1$.

The example above conceals some freedom. A coordinate can split
into two, with one family taking the pair as a unit and the other
choosing one of the two points. This preserves the intersection
condition and doubles the product. We will see that, together with
free coordinates, these splittings explain all cases of equality.

\begin{mainthm}
Up to exchanging families and permuting coordinates, all maximizing pairs
are as follows.
\begin{itemize}
\item For $t=0$ take full power sets on complementary supports.
\item If $t\ge1$ and $n\le 2t-1$, one family consists only of $[n]$, and the other is the complete level of $t$-sets.
\item If $t\ge1$ and $n\ge 2t-1$, choose $\kappa\in\{2t-1,2t\}$ disjoint nonempty blocks $D_1,\ldots,D_\kappa$, each of size one or two. One family consists of the unions of any $t$ blocks (the \emph{level}), and the other consists of all sets selecting one element in each block (the \emph{transversals}). Partition the unused coordinates arbitrarily between the two families. Each family can add any subset of its assigned coordinates to any of its members, and never uses a coordinate assigned to the other family.
\end{itemize}
\end{mainthm}

For $n\ge 2t-1$ the block description is that of Alon and
Lubetzky~\cite[Theorem 1.1, (4)--(5) and Figure 1]{ref3} for large $t$.

We use the deletion argument of Keevash and Sudakov~\cite[Lemmas 2.1 and 2.3]{ref2}.
The orthogonal affine coordinates, exposure of pivots in blocks and
directions supported on two coordinates come from Alon and
Lubetzky~\cite[Section 3]{ref3}. In a pair which survives deletion,
many coordinates must be forced by the exposed ones. There is also
an upper bound on the number forced, since each forced bit costs
entropy. Comparing the two accounts leaves a finite range
$9\le t\le255$, treated by exact rational arithmetic.

\section{Reduction and notation}

For $t=0$ disjoint supports suffice. For $t\ge1$ we first prove the upper bound $2^n c_t$ for every $n$, trivially true for $n<t$. Use induction on $n$ at fixed $t$. Suppose the bound fails and take a maximizing pair. By the following deletion argument every coordinate must have strict majority in both families. Indeed if it occurs in at most half of $\mathcal A$, discard those members and project both families off the coordinate. If any discarded member used it, the projection on $\mathcal B$ is injective by the cross condition. Otherwise it loses at most a factor two. In either case induction applies. Every member has size at most $2t-1$ by averaging against the opposite family, so $t=1$ forces the singleton case by strict majority. For $t\ge2$ a member’s complement has size at most $2t-3$ since opposite members have at most $t-1$ points there and every coordinate has strict majority. Thus $t\le n\le4t-4$.

Singletons satisfy the bound since $2^{-m}\binom mt$ has maximum $c_t$. Two members are impossible by strict majority. We also dispose of three members. The coordinates split into a common part of size $o$ and groups of sizes $u\ge v\ge w$ missed by exactly one of the three. A uniform random subset is compatible precisely when its four independent binomial counts $O,U,V,W$ satisfy
\[
 U=V=W=j,\qquad O+2j=t.
\]
All three groups have positive size since one missing group forces $j=0$, contradicting majority in the opposite family. For $w=1$, the probability of compatibility is at most $(c_t+c_{t-2})/8$, by bounding the probabilities of each fixed count in $U,V$ by $1/2$ and using $\Pr(O=h)\le c_h$. This is at most $c_t/3$ for $t\ge3$, as $c_{t-2}/c_t$ decreases and equals $8/5$ at three. For $t=2$, the mean of $W$ under a uniform member of the opposite family is strictly greater than $1/2$, and the mean of $O$ is at least $o/2$. Thus $o<2$, so $j=0$ is impossible. The $j=1$ contribution alone is at most $1/8=c_2/3$. For $w=2$, similarly $t>2$. With $c_i=0$ for negative indices the probability of compatibility is at most
\[
 \frac{c_t}{64}+\frac{c_{t-2}}{8}+\frac{9 c_{t-4}}{256}.
\]
Indeed, the bounds on the atoms at zero, one and two for $U,V$ are $1/4,1/2,3/8$ respectively. This expression is at most $c_t/3$ by checking $t=3,4$ and using the decreasing ratios from four onwards.

If $w\ge3$, the maximum atom of each of $U,V$ is at most $3/8$. The event $O+2W=t$ has probability at most $c_{\lceil t/4\rceil}$ by Sperner's theorem~\cite{Sperner}, since it is an antichain on $o+w\ge t/2$ bits. As $\sqrt j c_j$ is increasing, this yields at most $(3/8)^2 2c_t<c_t/3$.

Write $a,b$ for the dimensions of the two affine hulls. Each family is the entire binary slice of its affine hull by maximality. Their direction spaces are orthogonal. Every member of either family is perpendicular to all directions of the other. The span of the first family has dimension $a+1$, since its affine hull avoids zero. Therefore $k=n-a-b\ge1$. Choose disjoint sets of pivot coordinates for the two direction spaces, of sizes $a,b$. After choosing pivots for the first, projection onto the remaining coordinates is injective on the second direction space by orthogonality.

For density $\alpha=2^{-a}|\mathcal A|$ and $\beta=2^{-b}|\mathcal B|$, failure requires
\[
 \alpha\beta>g=2^k c_t.
\]
We use the strict-majority affine-slice bounds proved below. Both dimensions are at least three, since four members in dimension at most two force balanced pivots. Thus
\[
 \alpha\le H(a),\quad \beta\le H(b),\qquad
 H(j)=\begin{cases}
 5/8&3\le j\le5,\\
 9/16&6\le j\le7,\\
 17/32&j=8,\\
 33/64&j\ge9 .
 \end{cases}\qquad(1)
\]
In particular $g<25/64$.

\section{Exposure and residual directions}

Parameterize the first slice by its $a$ pivot bits. The other coordinates are affine functions of these bits, required to take values in $\{0,1\}$. Whenever some such constraint uses at least two unexposed bits, expose all its unexposed bits in one step. Stop when no such constraint remains. Let $r$ be the number of exposed bits and $F=a-r$ the number remaining. On the other side use $s$ and $G=b-s$. Neither $r$ nor $s$ can be zero: in that case the allowed pivot set is a product of one-bit sets, all of which must be unrestricted since the affine span has full pivot dimension. This contradicts strict majority.

For $j\ge0$ put $l(j)=2c_{\lceil(j+1)/2\rceil}$. At a step of size $j$ the current constraint accepts at most the fraction $l(j)$, conditional on the past. After flipping bits to make the nonzero coefficients positive, the accepted patterns form a union of two antichains. Their number is bounded by the sum of the two largest level sizes by the Erdős extension of Sperner's theorem~\cite{Erdos,ref3}. Define
\[
 f(0)=1,\quad f(1)=0,\qquad f(r)=\max_{2\le j\le r} l(j) f(r-j) \quad(r\ge2).
\]
Thus the exposed bits have at most $2^r f(r)$ possible patterns. In particular $\alpha\le f(r)$ and $\beta\le f(s)$. Also $f$ is nonincreasing from index two onward. For a maximizing partition of an integer at least three, shorten a part of size at least three by one, or if all parts are twos replace two of them by one three. Neither operation decreases the product.

\emph{Proof of (1).} We may suppose the dimension $d$ is at least three. In dimension at most two, at most four projected patterns exist and four imply balance. Assume the density exceeds $33/64$. Run the exposure procedure above, using all steps of size at least two before any unary step. Each such step of size $j$ contributes a factor at most $l(j)$. At least one such step is necessary by strict majority and full dimension.

For each remaining variable in turn, choose a constraint nontrivially restricting that variable for some assignment on the cube, since otherwise it is unrestricted and balanced. Suppose the allowed patterns on the already exposed variables have density $\rho$. Both values of the new variable can work only on a proper hyperplane of the old variables, or nowhere. Indeed its coefficient must be $\pm1$ for both values to work and then the remaining affine part has a prescribed value. A proper hyperplane contains at most half the cube by fixing all but one variable. Thus this step reduces density to at most $\rho/2+1/4$, halving excess over $1/2$.

There are at most two steps of size at least two since $(3/4)^3<33/64$. In case of two, both sizes must be at most three since $(5/8)(3/4)<33/64$. Afterward the density is at most $9/16$ in at most six exposed variables. In case of one, size eight or higher is excluded by $l(8)=126/256$. Sizes two or three leave density at most $3/4$, four or five at most $5/8$, six or seven at most $35/64$. With the halvings above these bounds give $9/16$ in dimension at least six, $17/32$ in dimension at least eight, and $33/64$ in dimension at least nine. For the cap $5/8$ in dimensions three to five the sole case requiring attention is one step on all three variables. To exceed $5/8$ requires all six possible accepted patterns. After flips, the two antichains must each have size three, so they are exactly the two middle levels. This gives balanced variables, a contradiction.

Thus for $2\le t\le8$ the density product bound $25/64< 2c_t$ already suffices after the small family cases. The remainder of the proof concerns $t\ge9$.

\emph{Refinement.} There is one refinement when $a>r$. If more than one step was used, $\alpha\le\max_{2\le i\le r-2} f(i)f(r-i)$, taking zero for an empty maximum. Otherwise the first constraint used all $r$ bits. Every remaining bit must occur in a nontrivial constraint, since otherwise it is unrestricted and balanced. For one such constraint, conditional on the exposed pattern, at most one bit value works except possibly on a proper affine hyperplane of the exposed bits. Indeed both values require coefficient $\pm1$ and a specific matching constant. If the remaining affine part is constant, a nontrivial constraint cannot accept both. For a hyperplane involving $i\ge1$ exposed bits, its fraction intersected with the first allowed constraint is at most $c_{\lceil i/2\rceil} l(r-i)$: first test the equation on its $i$ bits by Sperner and then test the first constraint on the others. Therefore, for $a>r$,
\[
 \alpha\le\max\left\{
 \max_{2\le i\le r-2}f(i)f(r-i),\quad
 \tfrac12\left[l(r)+\max_{1\le i\le r} c_{\lceil i/2\rceil}l(r-i)\right]\right\}.       \tag{2}
\]
The second density obeys the corresponding bound for $b>s$.

Each unexposed pivot has a direction vector in the affine hull, obtained by changing just that parameter by one. Within a family these $F$ vectors have disjoint supports, because no dependent coordinate uses two remaining bits. Each support contains its own pivot and no other pivot of this family. Its size is at least two by orthogonality to the opposite family and strict majority. Hence
\[
 F\le n-a,\qquad G\le n-b.                                           \tag{3}
\]
Two-element supports are swaps, since the corresponding opposite columns are proportional nonzero binary vectors and hence identical. Two-element supports of opposite families are therefore disjoint by orthogonality.

\section{Controlling the intersection by entropy}

Sample the two members independently and uniformly. Use base-two entropy, and put
\[
 D=\log_2(1/g),\qquad E=\log_2(f(r) f(s)/g).
\]
For each coordinate let $p_i,q_i$ be its two inclusion probabilities. Thus $t=\sum_i p_i q_i$. The sum of the entropy deficits of the individual pivot bits across both families is at most $-\log_2(\alpha\beta)<D$ by subadditivity. A Bernoulli bit of mean $1/2+z$ has deficit at least $2z^2/\ln 2$ by convexity or Pinsker's inequality. On each pivot bound $p_iq_i$ by the probability belonging to its pivot family, and elsewhere by one. Cauchy–Schwarz gives
\[
 t\le (n+k)/2+\sqrt{(n-k)D\ln 2/2}.                                  \tag{4}
\]

Conditional on all exposed bits in one family, each remaining bit is either forced or free, independently, because the allowed completions are exactly a product. Let $e_j$ denote the probability that the $j$th remaining bit is forced, indexing both families together. The conditional entropy of the unexposed bits of the first family equals $F$ minus the sum of its forcing probabilities. The exposed entropy is at most $r+\log_2 f(r)$. Using the analogous estimate on the other side gives
\[
 \sum_j e_j\le \log_2\frac{f(r)f(s)}{\alpha\beta}<E .
\]
Every coordinate in support $j$ has inclusion probability in the corresponding family at most $(1+e_j)/2$, since conditional on freedom it is balanced. Moreover a support of size three necessarily has $e_j=1$. Otherwise the vector on that support consists of three signs, because on one exposed pattern both values work. The resulting signed relation on the three opposite columns forces one to be the sum of two others, impossible because the latter two have overlapping ones by strict majority.

Keeping just two coordinates in each support, the baseline product bound is one outside all supports, one half for membership on one side and one quarter for membership on both sides. The increase due to forcing is at most $e_j/2$ per kept coordinate of support $j$ by the product bound on probabilities. The overlap size is at most $2\min(F,G)$, giving
\[
 t\le n-\max(F,G)-\tfrac12\min(F,G)+E.                                  \tag{5}
\]

Finally retain the pivot and up to three other coordinates in each support, keeping four if available. Let $H_2,H_3$ count the supports of sizes two and three on both sides combined. The overlap size $Q$ of the two unions of retained coordinates satisfies
\[
 Q\ge 4(F+G)-2H_2-H_3-n\ge 2n-4(k+r+s)-H_3 ,
\]
since $H_2\le n/2$. Off the overlap use the pivot estimate of (4), but for unexposed pivots use their forcing bounds. On the overlap use instead
\[
 p_i q_i\le \tfrac14+\tfrac12(e_j+e_{j'})
\]
for the two corresponding supports. In particular the baseline $(n+k)/2$ saves at least $Q/4$. There are at most $r+s$ exposed pivots, contributing total deviation at most $\sqrt{(r+s)D\ln 2/2}$. The forcing charge is at most half the retained size times $e_j$ for each support, because a retained pivot off the overlap is counted only once. Thus it is at most $2E-H_3/2$, absorbing the possible loss of $H_3/4$ above. We obtain
\[
 t\le r+s+3k/2+\sqrt{(r+s)D\ln 2/2}+2E.                              \tag{6}
\]

\section{Closing the bounds}

Suppose first $t\ge256$. Since $c_t\ge1/(2\sqrt t)$, $D+k\le1+(\log_2 t)/2$ and $D\le(\log_2 t)/2$. Also $E\le D$. Writing $R=r+s$, inequality (6) gives $R>0.88t$: if $R\le t$, the terms beyond $R$ are at most
\[
 2+\log_2 t+\tfrac12\sqrt{t\ln t}<0.12t,
\]
as seen at $256$ and by monotonicity of the ratios thereafter.

For all $j\ge2$,
\[
 f(j)\le \sqrt{8/(\pi(j+1))}.
\]
Indeed, the one-step estimate follows from $c_i\le1/\sqrt{\pi i}$ by Wallis. The cases through five follow directly, with $f(2)=f(3)=3/4$ and $f(4)=f(5)=5/8$. For a split $j=u+v$ with $u,v\ge2$, use $f(u)f(v)$ and assume $u\le v$. For $u=2,3,4$ and $j\ge6$ use $f(u)^2(j+1)\le v+1$, and otherwise $(u+1)(v+1)\ge (8/\pi)(j+1)$, completing the induction. Using (1) on the smaller of $r,s$ when it is at most eight, and $(r+1)(s+1)\ge8(R-8)$ otherwise, yields
\[
 \alpha\beta\le\frac58\sqrt{\frac{8}{\pi(R-8)}}<
 \frac2{\sqrt{\pi(t+1/2)}}\le 2c_t\le g,
\]
where the penultimate comparison is again Wallis. This is a contradiction.

For $9\le t\le255$, the accompanying \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/posets-and-topology/r011-ahlswede-cai-zhang-constant-union-conjecture/check.py}{rational enumeration} rules out all parameters by (1)–(6). This part of the proof depends on the computation. From the directory containing \texttt{anc/},
\texttt{python3 anc/checks/check.py} uses exact fractions and prints
\texttt{No feasible parameters for 9 <= t <= 255.} For each $k\ge1$ with $g\le25/64$, use upper bounds
\[
 D\le\min\{i\ge0:i\text{ integral},\ 2^i g\ge1\},\qquad
 E\le\tfrac32(f(r)f(s)/g-1),\qquad \ln 2\le7/10.
\]
The second follows from $\ln x\le x-1$ and $\ln2>2/3$. Swap families so $2\le r\le s$. First discard pairs of exposure counts with $\min(5/8,f(r))\min(5/8,f(s))<g$, then apply (6) by squaring the positive part. Loop over $\max(t,k+r+s)\le n\le4t-4$, apply (4), and take all $a\ge\max(3,r)$ and $b\ge\max(3,s)$ with $a+b=n-k$. Apply (3), (5), and then the density caps (1), (2) and $f$. We retain equality in all comparisons to accommodate the classification below. No tuple remains.

\section{Small ground sets}

This proves the upper bound $2^n c_t$ for every $t$. It remains to obtain $\binom nt$ when $t\le n<2t-1$. Induct on $t$. At each $i\in[n]$ restrict both families to members containing $i$ and remove $i$ from those members. The resulting families have constant intersection $t-1$ on $n-1\le2(t-1)-1$ points. Their product is at most $\binom{n-1}{t-1}$ by induction (at the endpoint the two formulas coincide). Summing counts every pair exactly $t$ times and yields $|\mathcal A||\mathcal B|\le\binom nt$. The family consisting only of $[n]$ against the full $t$th level attains it.\qed

\section{Equality in the constructions}

Each pair of complementary supports gives product $2^n$ at $t=0$.
For $t\ge1$ the two descriptions in Theorem~2 agree at $n=2t-1$.
Every block contributes one to a cross intersection precisely when the
level member contains it. If $d$ blocks are doubletons, the transversal
choices contribute $2^d$ and the unused points contribute
$2^{n-\kappa-d}$. The product is $\binom{\kappa}{t}2^{n-\kappa}=2^nc_t$.
We now prove necessity.

\section{Strictness in the irreducible case}

Call a pair irreducible when each coordinate occurs with strict majority in both families. The proof of the upper bound gives the following stronger statement for $t\ge1$.

If an irreducible pair has product $2^n c_t$, then $n=2t-1$, and one family is $\{[n]\}$ while the other is the full $t$th level.

Indeed strict majority and the singleton argument give this whenever a family has size one. Its sole member contains every coordinate, so all opposite members have size $t$ and equality forces the complete level. The possibility $n=2t$ is ruled out by strict majority on that level. For $t=1$ every member of an irreducible pair already has size at most one.

In the three-member estimates of the main proof, the comparison for $w=1$ is strict at $t=3$ and thereafter. For $w=2$ both initial comparisons are strict, and the bound for $w\ge3$ is strict. If $w=1$ and $t=2$, then $o<2$ and $j=1$ is forced. Thus every opposite member selects exactly one point in each nonempty group and none from the common part. Strict majority forces $o=0$ and all three groups to have size one. The opposite family is then $\{[3]\}$ and the original family is the level of pairs.

For two families of at least four members each, replace the failure assumption by $\alpha\beta\ge g$. For $t\le8$ the comparison $25/64<2c_t$ is strict. For $t\ge9$ allow $g\le25/64$, and replace strict signs on the entropy deficits and the total forcing probability by weak signs. All bounds (1) through (6) remain unchanged. The final estimate for $t\ge256$ is strict. For the finite range use the same enumeration, which keeps parameters attaining the density caps at equality in all four comparisons. Again no feasible parameters remain. This proves the statement.

\section{Reversing deletion}

Fix $t\ge1$ and prove the classification for $n\ge2t-1$ by induction on $n$. Call a coordinate active if both families use it somewhere. If one family never uses it, maximality makes its value completely free in the other family. Removing it halves the product, giving equality at the preceding dimension. This is impossible at $n=2t-1$ because the smaller optimum is strictly below $2^{n-1} c_t$ (or there are no feasible pairs). Otherwise induction applies and adjoining the free coordinate gives the listed form.

Suppose all coordinates are active. By the irreducible case we may assume some coordinate $i$ occurs in at most half the members of $\mathcal A$. Write $\mathcal A_0,\mathcal A_1$ for the projections obtained from members omitting and containing $i$, respectively. Projection of $\mathcal B$ is injective since $\mathcal A_1$ is nonempty. Let $\mathcal B'$ denote this projection. The pair $(\mathcal A_0,\mathcal B')$ has product at least $2^{n-1}c_t$. Thus $n>2t-1$, it is an equality pair, and $|\mathcal A_0|=|\mathcal A_1|$. Use induction to represent it by blocks as above. All its extra free coordinates, say $X$, must be free on the $\mathcal B'$ side, because $\mathcal B'$ still uses every coordinate somewhere.

Let $w(b)$ denote the lost bit of $b\in\mathcal B'$, so $w$ is a binary function that takes the value one somewhere. For every $a\in\mathcal A_1$,
\[
 |a\cap b|=t-w(b) \qquad(b\in\mathcal B').
\]
The crucial fact is that all choices of $a$ give \emph{the same function} of $b$.

\subsection{When the projected opposite family consists of transversals}

Here $|\mathcal A_0|=\binom{\kappa}{t}$. A set $a\in\mathcal A_1$ contributes one for each whole block it contains. Each partially chosen two-element block and each selected point of $X$ adds a separate freely varying binary contribution, so there is at most one of these. In all cases exactly $t-1$ whole blocks occur, since the minimum of $t-w$ is $t-1$.

If the varying bit comes from a two-element block, its identity and the selected element are fixed by $w$. Thus there are at most $\binom{\kappa-1}{t-1}$ choices of $a$. This is insufficient unless $\kappa=t=1$. In that case $X$ is empty by activity. Writing the block as $\{u,v\}$ with $u$ selected, the original pair is
\[
 \mathcal A=\{\{u,v\},\{u,i\}\},\qquad
 \mathcal B=\{\{u\},\{v,i\}\}.
\]
Exchange sides and use blocks $\{u\},\{v,i\}$.

Otherwise the extra contribution is absent, or it comes from a fixed point of $X$, again determined by $w$. No other point of $X$ can occur by activity. The bound $|\mathcal A_1|\le\binom{\kappa}{t-1}$ forces $\kappa=2t-1$, and all choices are used. Adjoin the block $\{i\}\cup X$, of size one or two. The rule for $w$ means $\mathcal B$ selects one point there, and $\mathcal A$ is now the level of $t$ blocks on $2t$ blocks.

\subsection{When the projected opposite family is the level}

Let $\tau$ count the two-element blocks, so $|\mathcal A_0|=2^\tau$. For $a\in\mathcal A_1$ put $d_j=|a\cap D_j|$. Every sum of $t$ of the $d_j$ is in $\{t-1,t\}$, by taking the free bits of $b$ zero. The same sums hold for all $a$. If $\kappa>t$, comparing sums differing by one index shows that the vector $d$ is fixed, and that its entries differ by at most one. For $\kappa=t=1$ the vector is fixed directly. Since the minimum of these sums is $t-1$, the entries are zeros and ones with at least one zero.

For $t\ge2$ there is exactly one zero, as two could be selected together. All other entries are one. Some sum is therefore $t$, and no point of $X$ can occur in $a$, whence $X$ is empty by activity. The same reasoning applies for $t=1$ if at least one entry is one, since then $\kappa=2$. In either case the missed block must be a singleton, because missing a doubleton gives at most $2^{\tau-1}$ choices. Every choice in the other blocks is used. Adjoin $i$ to this singleton to get a two-element block. The transversals choose one of its two elements and the level chooses both or neither, as required.

The remaining case is $t=1$ and all entries zero. The intersection function on the free bits determines the entire set $a\subseteq X$. It has size at most one. Hence $|\mathcal A_1|=1$, all old blocks are singletons and $X=a$ by activity. Let $D$ be the union of the old blocks, of size one or two. The two sets of $\mathcal A$ are $D$ and $\{i\}\cup X$, and $\mathcal B$ consists of their transversals. This too is on the list.

\section{The smaller ground sets}

For $t\le n<2t-1$ induct on $t$. If $n=t$ both families consist only of $[n]$. Otherwise equality in the averaging argument for the product bound forces equality for every restricted pair obtained by retaining members containing $i$ on both sides and deleting $i$. As $n-1\le 2(t-1)-1$, each restricted pair is a singleton full set against the complete $(t-1)$st level. The orientations agree for all $i$. Indeed, if the side containing all $t$-sets through $i$ were the singleton side at $j$, a $t$-set through both $i$ and $j$ would have to be $[n]$, impossible for $2\le t<n$. Consequently one family consists only of $[n]$ and the other contains exactly all $t$-sets. This proves the classification.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean theorems \texttt{acz\_formula}, \texttt{acz\_intersection} and
\texttt{acz\_union} give the formula and both maxima in Theorem~1.
The corresponding \texttt{acz\_intersection\_equality} and
\texttt{acz\_union\_equality} give both directions of Theorem~2,
with complementation for unions. The entropy argument and the script
are outside this formalization. The formal proof counts largest fibres of affine slices and compares binomial ratios. It avoids the finite computation of Section~4.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/posets-and-topology/r011-ahlswede-cai-zhang-constant-union-conjecture/lean-proof.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/posets-and-topology/r011-ahlswede-cai-zhang-constant-union-conjecture/PROOF.md}{archived version}~\cite{Archive}
describe the formal results. The accompanying package contains 36 Lean source files.

\kiwideclarations{Archive}{the theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}